\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor,hyperref}
\definecolor{navy}{RGB}{19,48,74}\definecolor{ocean}{RGB}{0,105,109}
\hypersetup{colorlinks=true,urlcolor=ocean,citecolor=ocean,linkcolor=navy,pdftitle={Sharp second-order regularity of Gaussian assignment along covariance segments},pdfauthor={Daniel Kanaan}}
\newcommand{\sect}[1]{\par\medskip{\large\sffamily\bfseries\color{navy}#1}\par}
\newcommand{\head}[1]{\par{\bfseries\color{ocean}#1}\enspace}
\newcommand{\R}{\mathbb R}\newcommand{\E}{\mathbb E}\newcommand{\Prb}{\mathbb P}
\newcommand{\V}{\mathcal V}\newcommand{\loc}{\mathrm{loc}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\lean}[1]{\texttt{\small #1}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\begin{document}
{\small\sffamily\color{ocean}RESEARCH ARTICLE \quad / \quad GAUSSIAN GEOMETRY}\\[10pt]
{\LARGE\bfseries\color{navy}Sharp second-order regularity of Gaussian\\[4pt] assignment along covariance segments\par}
\vspace{5pt}
{\large Daniel Kanaan}\qquad \href{https://orcid.org/0009-0006-5641-1345}{ORCID 0009-0006-5641-1345}
\par\smallskip\hrule\medskip
\head{Abstract.}We study the optimal expected score of a Gaussian assignment with prescribed label probabilities. The restriction to every open segment of positive semidefinite covariance matrices has a locally Lipschitz second derivative. The segment may lie entirely in the singular locus. With four equal probabilities, an explicit rank-two segment has a nonzero absolute cubic term at its midpoint. We compute both one-sided derivatives of the curvature. Our proofs combine a quantitative estimate for moving interfaces with a one-dimensional median problem. The main statements have Lean 4 formalizations.

\sect{1. Statement and scope}
Let $p$ be a probability vector on a nonempty finite set $I$. For $Z\sim N(0,K)$ put
\[
 \V_p(K)=\inf_{b\in\R^I}\left\{\E\max_{i\in I}(Z_i+b_i)-\sum_i p_i b_i\right\}.
\]
The dual variables $b_i$ are called prices. Adding the same scalar to every price preserves the objective. Our concern is variation of the optimized value as the covariance changes.

\head{Theorem A.}For any real symmetric positive semidefinite $G,H$, the function
$f(t)=\V_p((1-t)G+tH)$ belongs to $C^{2,1}_{\loc}(0,1)$. In particular $f''$ is Lipschitz on each compact subinterval. Zero masses and coincident scores are allowed.

\head{Theorems B and C.}Let $X,Y$ be independent standard normals. Write $c=\sqrt{2/\pi}$, $a=\sqrt{(1+r)/2}$ and $b=\sqrt{(1-r)/2}$ for $|r|<1$. For the scores $(aX,-aX,bY,-bY)$ with all masses $1/4$, let $F(r)$ denote the value. Then
\begin{align}
 F''(0)&=-\frac1{c\pi^2},&
 (F'')'(0^-)&=\frac1{c\pi^3},&
 (F'')'(0^+)&=-\frac1{c\pi^3},\tag{B}\\
 F(r)&=c-\frac{r^2}{2c\pi^2}-\frac{|r|^3}{6c\pi^3}+O(r^4).\tag{C}
\end{align}
Here the covariance is affine in $t=(1+r)/2$. Its two blocks are $tJ$ and $(1-t)J$, where $J$ has diagonal entries $1$ and off-diagonal entries $-1$. Thus Theorem A cannot be upgraded to $C^3$ in general. Derivatives in (B) are taken with respect to $r$.
\newpage
\sect{2. What changes when the covariance varies?}

The price Hessian in semi-discrete optimal transport is a weighted graph Laplacian. Kitagawa, Mérigot and Thibert \cite{KMT} give $C^{2,\alpha}$ control under their compact-domain assumptions, including $\alpha=1$ for Lipschitz densities. De Gournay, Kahn and Lebrat \cite{GKL} study differentiation with respect to the discrete measure. Lavier \cite{Lav} analyzes geometric conditions for joint second derivatives. These results identify much of the local mechanism. In the present problem the source has unbounded support and the value is taken after minimization.

Among the Gaussian notes \cite{Zha,Qua,Con}, \cite[Section 5]{Qua} gives a $C^2$ argument with deficient site rank, including vanishing facets. The earlier polytope preprint \cite{Win} proves a curvature criterion on covariance segments. We focus on the modulus of continuity of the optimized curvature and its failure to be differentiable at an explicit configuration. We give a fixed-support proof of A. Section 6 explains the moving-site implementation in Lean.

\head{Reduction.}Delete labels of zero mass. Dropping them gives a lower bound and sending their prices to $-\infty$ gives the reverse bound by dominated convergence at any fixed remaining prices. Put $K_t=(1-t)G+tH$ on the reduced index set. Since both endpoint matrices are positive semidefinite,
\[
 \ker K_t=\ker G\cap\ker H,\qquad 0<t<1.
\]
Thus $E=(\ker K_t)^\perp$ is fixed. Scores have the form $\ell_i(x)=x_i$ on $E$ with density $\rho_t$ there. Combine identical restrictions, adding their probabilities. Within a group, replacing all prices by their maximum leaves the maximum score unchanged and can only decrease the objective. This proves equality after merging. One group gives a constant value. Henceforth all masses are positive and $\ell_i$ are distinct. We identify $\ell_i$ with vectors in $E$.

On every compact interior interval all eigenvalues of $K_t|_E$ are bounded above and separated from zero. The Gaussian formula then gives, for the finitely many derivatives needed below,
\[
 |\partial_t^j \partial_x^\beta\rho_t(x)|\le C(1+\norm{x})^N e^{-\eta\norm{x}^2}
 \quad(\eta>0).
\]
Write $M_b(x)=\max_i(\ell_i(x)+b_i)$, $C_i(b)$ for the closed winning cells, and $J(t,b)=\int_E M_b\rho_t-p\cdot b$. On $\sum b_i=0$ the lower bound
$J\ge\max_i b_i-p\cdot b\ge(\min_i p_i)(\max b_i-\min b_i)$
gives coercivity. A minimizer exists. Since ties are null, differentiation in prices gives $\partial_{b_i}J=\int_{C_i(b)}\rho_t-p_i$. The components sum to zero, so every minimizing cell has positive mass. These masses vary continuously by dominated convergence. Positivity persists locally.
\newpage
\sect{3. Quantitative interface control and minimization}

\head{Interface formula.}Fix an interior parameter and a minimizing price vector. Work in a neighborhood with positive cell masses. For $i\ne j$ set $n_{ij}=\ell_i-\ell_j$, $H_{ij}=\{n_{ij}\cdot x=b_j-b_i\}$ and
\[
 w_{ij}(t,b)=\frac{1}{\norm{n_{ij}}}\int_{C_i(b)\cap C_j(b)}
             \rho_t(x)\dd\mathcal H^{\dim E-1}(x).
\]
The off-diagonal price derivatives of the cell masses are $-w_{ij}$. Indeed, varying only $b_j$ moves one threshold in $C_i$. Slice in the unit direction of $n_{ij}$ and differentiate the resulting one-dimensional integral. A third equality on $H_{ij}$ has zero surface measure unless it holds on the whole hyperplane. In that case three affine functions coincide there and their gradients are collinear. One is a strict convex combination of the other two, so it cannot win on an open set. This contradicts positive mass. The Gaussian bound justifies passing to the slice limit. The diagonal follows by shifting all other prices in the opposite direction and using their continuous partial derivatives.

\head{Local Lipschitz estimate.}Translate $H_{ij}$ along its normal, leaving the tangential coordinate $y$ fixed. The displacement is linear in the price increment. Each rival imposes a linear inequality in $y$ with a fixed normal and an affine threshold. A zero tangential normal has a nonzero gap by the preceding argument, hence a constant decision locally. Otherwise a change of decision lies in a strip of width at most $C\norm{\Delta b}$. For a unit vector $u$, integration first in the $u$ direction gives
\[
 \int_{\{y:\,d\le u\cdot y\le d+h\}} (1+\norm{y})^N e^{-\eta\norm{y}^2}\dd y
 \le C_{N,\eta,\dim E} h,\qquad h\ge0.
\]
This follows by absorbing the polynomial into half of the exponential. Sum over rivals. The integrand on the common region changes by at most an integrable envelope times $|\Delta t|+\norm{\Delta b}$. Thus all weights are locally Lipschitz, including at a vanishing interface. In dimension one only the constant-decision case occurs on a point slice.

For $J_{tb}$ use the same strip estimate on full cells with $\partial_t\rho_t$. For $J_{tt}$ use $|M_b-M_{b'}|\le\norm{b-b'}_\infty$ and the density bounds. This proves local $C^{2,1}$ regularity of $J$ near the optimum.

\head{Eliminating prices.}The positive-weight graph is connected. Join generic interior points of two cells by a segment avoiding intersections of codimension at least two. Each change of winner crosses a facet with positive Gaussian density. Hence $J_{bb}$ is invertible on the zero-sum subspace. By convexity and local strict convexity the minimizer is unique there. The implicit function theorem gives a local $C^1$ price $b(t)$. With inverse on that subspace,
\[
 f''=J_{tt}-J_{tb}(J_{bb})^{-1}J_{bt}.
\]
All blocks are locally Lipschitz along $b(t)$, and the inverse is locally bounded and locally Lipschitz. This proves A.
\newpage\sect{4. The diamond and its optimal price}

\head{Reduction to a median.}By convexity and invariance under the two sign swaps we may average prices within each opposite pair. A common shift then gives prices $-q/2$ on the first pair and $q/2$ on the second. Put $D=a|X|-b|Y|$. The objective becomes
\[
 J_r(q)=\tfrac12\E\big[a|X|+b|Y|+|D-q|\big].
\]
Any median of $D$ minimizes it. Exchanging the two pairs shows that $F$ is even. For $u=aX$ and $v=bY$, both $u+v$ and $u-v$ are standard normal. Hence
\[
 2J_r(0)=2\E\max(|u|,|v|)=\E|u+v|+\E|u-v|=2c.
\]
 At $r=0$ the difference is symmetric, so $F(0)=c$.

\head{The two half-lines.}Write $\varphi$ for the standard normal density, $T$ for its upper tail and $k=b/a$. On $X>0,Y<0$, use orthogonal coordinates $x=aX+bY$, $y=bX-aY$. For $x>0$ the quadrant conditions reduce to $y>kx$. The axes and the tie lines have probability zero. Reflection into all four quadrants gives the densities on $x>0$ of $D$ and $-D$, respectively,
\[
 p_r(x)=4\varphi(x)T(kx),\qquad p_{-r}(x)=4\varphi(x)T(x/k).
\]
The common limit at zero is $c$. The angular proportion of the positive region gives
$\delta=\Prb(D>0)-1/2=2\arctan(a/b)/\pi-1/2=\arcsin(r)/\pi$.

\head{Uniform approximation.}Take $r>0$ small. The unique median $m$ satisfies $\int_0^m p_r=\delta$. Since $p_r$ is uniformly above $c/2$ near $(r,x)=(0,0)$ and $\delta\le 2r/\pi$, we have $0<m\le Lr$, $L=4/(\pi c)$. Integrating $-J_r'$ gives, for $0\le q\le Lr$,
\begin{align*}
 J_r(0)-J_r(q)&=\delta q-\int_0^q(q-x)p_r(x)\dd x\\
 &=M(q)+O(r^4),\qquad M(q)=rq/\pi-cq^2/2+c^2q^3/6 .
\end{align*}
Indeed $p_r(x)=c-c^2x+O(rx+x^2)$ uniformly there by Taylor's theorem and $k=1+O(r)$. The bias error is $O(r^3q)$ and the integrated density error is $O(rq^3+q^4)$.

Put $u=r/(\pi c)$ and $S=m^2+mu+u^2$. Direct completion of the square gives
\[
 M(m)-M(u)=-\tfrac c2(m-u-cS/6)^2+c^3 S^2/72\le c^3 L^4 r^4/8.
\]
Testing $u$ gives the opposite bound on the optimal gain. Thus $c-F(r)=M(u)+O(r^4)$. Substitution and evenness prove (C).
\newpage
\sect{5. Recovering the one-sided slopes}

Set $A_0=1/(c\pi^2)$ and $B_0=1/(c\pi^3)$. On the right of zero let
\[
 R(x)=F(x)-c+A_0x^2/2+B_0x^3/6 .
\]
By (C), $|R(x)|\le Cx^4$ near zero. Theorem A applied to the two-block covariance, followed by the affine reparametrization, makes $R''$ Lipschitz there with some constant $K$. Two applications of the mean value theorem give
\[
 h^{-2}\big(R(x+2h)-2R(x+h)+R(x)\big)=R''(\xi),
 \qquad x<\xi<x+2h .
\]
For $0<h\le x$ and $x$ small we obtain
\[
 |R''(x)|\le 2Kh+324Cx^4/h^2 .
\]
Take $h=dx$ for fixed $0<d\le1$. Dividing by $x$ and taking the upper limit as $x\downarrow0$ bounds the limit superior of $|R''(x)|/x$ by $2Kd$. Now send $d$ to zero. This proves $R''(x)=o(x)$, and continuity yields $R''(0)=0$. Thus $F''(0)=-A_0$ and the right slope is $-B_0$. Evenness reverses its sign on the left. This proves (B) without differentiating an asymptotic error term.

\head{Sharpness and its limits.}The chord value is $F(2t-1)$. Its midpoint curvature is $-4A_0$ and its left and right curvature slopes are $8B_0$ and $-8B_0$. Differentiability of the curvature fails despite positive masses. This example has rank two throughout the open segment. It gives no obstruction in the positive definite cone.

In fact, if the score differences against one reference label have nonsingular covariance, the value is locally smooth in covariance. After removing zero masses, subtract the reference score and fix its price to zero. Translate the remaining price vector into the density of the differences. The maximum is now fixed with at most linear growth. All derivatives in the translated mean and positive definite covariance have local Gaussian envelopes. The price Hessian is invertible in this gauge by the same graph argument. The smooth implicit function theorem gives the assertion. This observation is separate from the formal results.

\head{Endpoint check.}For the two equally weighted scores $\pm\sqrt t X$ the value is $c\sqrt t$ by symmetry. Thus no general assertion at a singular endpoint follows from Theorem A.
\newpage
\sect{6. Formalization and references}
\small
\head{Lean 4.36.0.}The archive uses Mathlib. The proof of A in Sections 2--3 fixes the support and varies its density. The formal proof instead realizes the sites in two orthogonal blocks scaled by $\sqrt{1-t}$ and $\sqrt t$. It bounds moving Gaussian interfaces and eliminates the price variation through the stationary quadratic form. Both constructions give the same centered Gaussian law. The prose proof and the smoothness observation in Section 5 are independent arguments.

\begin{tabular}{@{}ll}
\textbf{Declaration in the V5 archive}&\textbf{Content}\\[3pt]
\lean{WinterFinish.theoremA} & Gram formulation and compact bounds\\
\lean{WinterFinish.gaussianA} & Gaussian realizations of the chord\\
\lean{WinterDiamond.theoremC} & Two-sided fourth-order error bound\\
\lean{WinterDiamond.theoremB} & Curvature and unequal one-sided slopes\\
\lean{WinterDiamond.sharpChord} & Positive masses and failure of $C^3$
\end{tabular}

\head{Provenance.}The earlier polytope work \cite{Win} concerns \href{https://mathoverflow.net/questions/466455}{Winter's question}. Daniel Kanaan directed this follow-up and requested counterexample searches, formal verification and comparison with prior work. OpenAI's ChatGPT developed the arguments, drafted the text, generated the formalization and verification scripts, and ran the checks within the same research process.

\head{Proof files.}\href{https://github.com/cedredany-cyber/winter-polytopes/releases/download/winter-c21-v1/Winter-Lean.zip}{Lean supplement V5, including replay instructions and logs}. All 240 modules were rebuilt from source. The nine audited statements use only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Archive SHA-256\par
{\footnotesize\ttfamily e9a1022100c1b3711acbac5a0b3ccd06ed2ce2bf6c1886e6c38a834390567df0}
\renewcommand{\refname}{\large\sffamily\color{navy}References}

\end{document}